\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[width=156mm,height=238mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{marine}{RGB}{26,71,102}
\hypersetup{colorlinks=true,allcolors=marine,pdftitle={CGI 94 — When Can a Change of Basis Hide a Matrix Difference? Sharp Noise Thresholds and Weighted Separation},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{remark}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\U}{\operatorname{U}}
\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\spr}{\operatorname{spr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\arsinh}{\operatorname{arsinh}}
\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\cD}{\mathcal D}
\newcommand{\e}{\mathrm e}
\newcommand{\op}{\mathrm{op}}
\numberwithin{equation}{section}
\newcommand{\tr}{\operatorname{tr}}
\title[CGI 94 --- Weighted matrix separation]{CGI 94 --- When Can a Change of Basis\\
Hide a Matrix Difference?\\
Sharp Noise Thresholds and Weighted Separation}
\author{Rui Hao}\date{2 January 2027}
\dedicatory{\upshape This is the ninety-fourth paper in the series \emph{Complex Geometry of Integers}.}
\begin{document}
\begin{abstract}
We study the smallest weighted distance between two tuples of matrices
when each tuple admits a common change of basis of bounded condition
number. Half this distance is the sharp error threshold for distinguishing
the tuples. For a small simultaneous similarity of a fixed tuple, we
estimate the distance by the exact costs of matching successive prefixes.
The estimate is uniform over nonincreasing positive weights when the
first variations of the costs are strictly increasing. We determine the
correction in a two-dimensional example with equal first variations.
For involutions of the same signature we compute the exact distance
for every unitarily invariant norm. In a three-dimensional example we
evaluate both critical slopes and show how a fixed reference preserves
a positive residual distance at every finite budget.
\end{abstract}
\maketitle

\section{Comparing tuples in unknown bases}

Can two instruments distinguish the matrices
\[
 A=\begin{pmatrix}0&1\\1&0\end{pmatrix},
 \qquad B=\begin{pmatrix}0&4\\1/4&0\end{pmatrix}
\]
if each instrument has an unknown basis and an additive error bounded in Frobenius norm?
Both matrices square to the identity and have eigenvalues $1,-1$.
Allow each change of basis to have condition number at most $K\ge1$.
By Theorem~\ref{th:invol}, the smallest Frobenius distance between the
two possible noiseless readings is
\[
 d(K)=\frac{\sqrt{17}}4\max\{4/K-K,0\}.
\]
Indeed for $1\le K\le2$ the closest pair has upper right entries
$K$ and $4/K$, with their reciprocals in the lower left.
At $K=2$ the matrices can coincide.
At $K=3/2$ the critical error radius for each instrument is
\[
 \frac{d(3/2)}2=\frac{7\sqrt{17}}{48}=0.601286\ldots .
\]
An error bound of $0.60$ therefore guarantees distinction.
At $0.61$ the midpoint of the closest pair is a possible reading
for either matrix. We now consider several measurements for which
each instrument must use the same basis throughout.

Fix $A_1,\ldots,A_m,J\in\C^{n\times n}$. Write $S=\exp(hJ)$ and
$B_i=SA_iS^{-1}$, where $h>0$ is small. For $b\ge0$ and
$w_1\ge\cdots\ge w_m>0$ define
\begin{equation}\label{eq:dist}
 d_w(h,b)=
 \min_{\kappa(X),\kappa(Y)\le\e^b}
 \max_{1\le i\le m}w_i\|XA_iX^{-1}-YB_iY^{-1}\|_F ,
\end{equation}
with $X,Y$ invertible and $\kappa(X)=\|X\|_\op\|X^{-1}\|_\op$
for the Euclidean operator norm. The minimum is attained by compactness
after normalization. With additive errors of Frobenius norm at most
$\epsilon/w_i$ in each position, the two alternatives can be
distinguished for every admissible basis and error precisely when
$2\epsilon<d_w(h,b)$. At equality the midpoint of a minimizing
pair is consistent with both.

For each prefix put
\begin{equation}\label{eq:p}
 \cD_i=\{C:[C,A_j]=0,\ j\le i\},\qquad
 p_i(h)=\tfrac12\min_{T\in S\cD_i,\ T\ {\rm invertible}}\log\kappa(T).
\end{equation}
These are the exact thresholds for matching the first $i$ entries.
Indeed $T=Y^{-1}X$ costs at most $2b$ in logarithmic condition
number. Conversely if $T=U\Sigma V^*$ is a singular value
decomposition, take $X=\Sigma^{1/2}V^*$ and
$Y=\Sigma^{-1/2}U^*$. Both have condition number $\sqrt{\kappa(T)}$.

Write $\Herm Z=(Z+Z^*)/2$ and let $\spr H$ denote the spectral
diameter of a Hermitian matrix. Put
\[
           a_i=\tfrac12\min_{C\in\cD_i}\spr\Herm(J+C).
\]
Use $x_+=\max(x,0)$. The constants in $\asymp$ below are
independent of $h,b$ and all weights.

\begin{theorem}\label{th:main}
For every fixed tuple and $J$, $p_i(h)=ha_i+O(h^2)$.
If $a_1<a_2<\cdots<a_m$, then for all sufficiently small $h>0$,
\begin{equation}\label{eq:main}
      d_w(h,b)\asymp\max_{1\le i\le m}w_i(p_i(h)-b)_+ .
\end{equation}
The lower bound needs no strictness. The first slope may be zero.
\end{theorem}

Replacing $p_i(h)$ in \eqref{eq:main} by its first-order term can
move an exact threshold. The next theorem shows a further issue.
Even using the exact costs, equality of two slopes can change the
dependence on the weights.

\begin{theorem}\label{th:tie}
Let $A_1=E_{11}$, $A_2=E_{12}$ and $J=2E_{12}$ in dimension two.
Then
\[
 p_1=\tfrac12\arsinh(2h),\qquad p_2=\arsinh(h),\qquad
 p_2-p_1\sim h^3/2,
\]
and, uniformly for $b\ge0$ and $w_1\ge w_2>0$,
\begin{equation}\label{eq:tie}
 d_w(h,b)\asymp
  w_1(p_1-b)_++\min(w_1,w_2/h)(p_2-b)_+ .
\end{equation}
\end{theorem}

For $b=p_1$ and $w_1=w_2/h$, the right side of \eqref{eq:main}
underestimates the distance by a factor of order $1/h$.
Section~\ref{sec:invol} gives an exact formula for a single
involution, including examples with arbitrarily many thresholds.
Section~\ref{sec:ref} treats two measurements in one basis, where
one is a fixed reference.

\subsection*{Relation to matrix observations}
In CGI~77 \cite{H77}, several experiments on a matrix word share one
unknown basis. CGI~82 \cite{H82} determines how many dimensions
suffice to encode several triangular representations and additive
data, including transports on a punctured plane.
Given two candidate paths, one can collect their transport matrices
under the same list of experiments into two tuples. The distance
in \eqref{eq:dist}, defined for arbitrary tuples, then tests robustness
to bounded changes of basis and additive errors. Applying
Theorem~\ref{th:main} further requires the small common similarity
and slope hypotheses stated there.

Lipschitz bounds for matrix group actions, including simultaneous
similarity, were studied by Pierce and Rodman \cite{PR}. Here the
distance is minimized subject to two condition number constraints.
The main issue is to satisfy the constraint while retaining exact
agreement of all entries preceding the first unmatched one, uniformly
as the weight ratios vary. For involutions we use the reciprocal
singular value structure in \cite{FH} and the singular value
inequality of Mirsky \cite{Mi}.

\section{Proof of Theorem~\ref{th:main}}

\subsection*{Optimal intertwiners close to the identity}
For a fixed $i$, choose an optimal $T\in S\cD_i$ normalized by
$\|T\|_\op=1$. Such a minimizer exists by compactness since $S$
is feasible and $p_i=O(h)$. Write $C=S^{-1}T$. We have
$C^*C=I+O(h)$, so the distance of $C$ from
$\mathcal U_i=\cD_i\cap\U(n)$ tends to zero by compactness.
Choose a nearest $U\in\mathcal U_i$ in Frobenius norm.
Then $H=CU^*-I$ belongs to $\cD_i$ and is real orthogonal to
its skew-Hermitian part $\{Z\in\cD_i:Z^*=-Z\}$, by varying $U$
along $\e^{tZ}U$. On the corresponding orthogonal complement in
$\cD_i$, the real linear map $H\mapsto H+H^*$ is injective. Hence
\[
             \|H\|_F\le C_i\|H+H^*\|_F
                    \le C_i'(h+\|H\|_F^2).
\]
Since $H=o(1)$, we have $H=O(h)$. Replacing $T$ by $TU^*$ gives
a normalized optimum $T_i=I+O(h)$. This argument does not
require $\cD_i$ to be closed under adjoints.

Uniformly for bounded $Z$,
\begin{equation}\label{eq:exp}
          \log\kappa(I+hZ)=h\spr\Herm Z+O(h^2).
\end{equation}
This follows by taking the extreme eigenvalues of
$I+2h\Herm Z+h^2Z^*Z$. The minimum defining $a_i$ is attained. After quotienting Hermitian matrices by the real scalars,
spectral diameter is a norm and the feasible image is an affine
subspace. For a minimizing $C$ take $S(I+hC)$ in \eqref{eq:p}.
Conversely, $S^{-1}T_i=I+hC_i$ with $C_i\in\cD_i$ uniformly bounded.
Applying \eqref{eq:exp} in both directions proves the expansion.

\subsection*{Lower bound}
We may assume $b<p_m=O(h)$, since otherwise all entries align.
Normalize $T=Y^{-1}X$ to operator norm one for a minimizing pair.
Then
\begin{equation}\label{eq:resid}
 \|TA_j-B_jT\|_F\le C d_w(h,b)/w_j .
\end{equation}
Indeed the left side is bounded by $\kappa(Y)$ times the
corresponding measurement difference. Multiplying by $S^{-1}$ on
the left gives the commutators of $S^{-1}T$ with $A_j$.
A fixed linear map bounds distance to its kernel by a constant
times its output norm, so
\[
                    \dist(T,S\cD_i)\le C_i d_w(h,b)/w_i .
\]
If the right side is small, a nearest point is invertible and its
half logarithmic condition number differs from that of $T$ by
$O(d_w/w_i)$, by the Lipschitz bounds for singular values near one.
Otherwise the desired inequality follows from $p_i=O(h)$.
Thus $w_i(p_i-b)_+\le C d_w$ for every $i$.

\subsection*{Upper bound}
Let $i$ be the first index with $b<p_i$. If none exists the distance
is zero. In constructing an admissible relative $T$ close to the
identity, the singular value splitting after \eqref{eq:p} gives
matrix differences bounded by a constant times the intertwining
residuals $\|TA_j-B_jT\|_F$, since $T,Y$ and their inverses are
uniformly bounded under this choice.

If $i=1$, raise each singular value of $T_1$ below $\e^{-2b}$
to this number. The change is $O(p_1-b)$, so the first residual
is of this order and all later residuals are $O(h)$. For $j>i$
we have $p_j-b\gtrsim h$ by the strict slope gaps.

For $i>1$ set $\Delta=p_i-p_{i-1}\gtrsim h$ and
$T(t)=(1-t)T_i+tT_{i-1}$. Each of these matrices intertwines the
first $i-1$ entries and has operator norm at most one. Applying the
squared norm identity for a convex combination to every unit vector,
\[
 \sigma_{\min}(T(t))^2
  \ge (1-t)\e^{-4p_i}+t\e^{-4p_{i-1}}-C t(1-t)h^2 .
\]
Convexity of the exponential and the logarithm estimate near one give
\[
 \tfrac12\log\kappa(T(t))\le p_i-t\Delta+C't(1-t)h^2 .
\]
Take $t=\min(1,2(p_i-b)/\Delta)$. At $t=1$ the budget is met
exactly or with slack. For $t<1$ the error term is at most
$t\Delta/2$ for small $h$. The $i$th residual is $O(th)=O(p_i-b)$,
and every later one is $O(h)$. This proves \eqref{eq:main}.

\section{The cost of equal first variations}

\begin{proof}[Proof of Theorem~\ref{th:tie}]
Here $S=I+2hE_{12}$. Intertwiners of the first entry have the form
$S\diag(x,y)$ and the second forces $x=y$. With
$s=\log|x/y|$, direct evaluation of the squared Frobenius norm
divided by twice the absolute determinant gives
\begin{equation}\label{eq:phi}
 \phi(s)=\tfrac12\log\kappa(S\diag(x,y))
   =\tfrac12\arcosh\big(\sqrt{1+4h^2}\cosh(s-s_*)\big),
 \qquad s_*=\tfrac12\log(1+4h^2).
\end{equation}
Thus $p_1=\phi(s_*)$, $p_2=\phi(0)$, yielding the stated formulas
and expansion. Write $g=p_2-p_1\asymp h^3$.
On $0\le s\le s_*$ the derivative has magnitude at most $C h$
and $\phi$ is convex, both by differentiating \eqref{eq:phi}.
Therefore
\begin{equation}\label{eq:loss}
          p_2-\phi(s)\le C h |s|\quad(s\in\R),\qquad
          p_2-\phi(s)\ge s g/s_*\quad(0\le s\le s_*).
\end{equation}
For the first inequality outside the interval use monotonicity
on $s<0$ and $g=O(hs_*)$ on $s>s_*$.

For the lower bound let $b<p_2$, $d=d_w(h,b)$. We already have
$d\gtrsim w_1(p_1-b)_+$. If $d/w_2$ exceeds a fixed small constant,
the other bound is automatic since $p_2=O(h)$. Otherwise, by
\eqref{eq:resid} and projection to the first intertwiner space,
a normalized minimizing $T$ lies within $O(d/w_1)$ of
$S\diag(x,y)$ with both moduli bounded above and below. Thus
$\phi(s)\le b+O(d/w_1)$. Its second residual is $|x-y|$,
so $|s|\le C d/w_2$. By \eqref{eq:loss},
\[
             p_2-b\le C d(1/w_1+h/w_2),
\]
as required.

For one upper bound clip the singular values of a normalized $S$
as in Section~2 at cost $O(w_1(p_2-b))$. For the other, if
$p_1\le b<p_2$, choose $s\in[0,s_*]$ with $\phi(s)=b$.
Then $S\diag(\e^s,1)$ matches the first entry and costs at most
$C w_2 s\le C'w_2(p_2-b)/h$ on the second.
If $b<p_1$ start at $s=s_*$ and clip after normalization.
The total cost is $O(w_1(p_1-b)+w_2h^2)$, and
$h^2\lesssim(p_2-b)/h$. Taking the better bound proves
\eqref{eq:tie}. For $b\ge p_2$ both sides vanish.
\end{proof}

\section{Exact distances for involutions}\label{sec:invol}

Let $A,B$ be involutions of the same signature, meaning that their
$+1$ and $-1$ eigenspaces have matching dimensions. Write $r$ for
the smaller dimension. Record the logarithms of the largest $r$
singular values in decreasing order as $s_i$ for $A$ and $t_i$
for $B$. These numbers are nonnegative. Let $\|\cdot\|_\Phi$
be any unitarily invariant norm, given by the symmetric gauge
$\Phi$ on singular values.

\begin{theorem}\label{th:invol}
For each $i$ move $s_i,t_i$ towards one another by
$\min(b,|s_i-t_i|/2)$ each, obtaining $s_i',t_i'$. Then
\begin{multline}\label{eq:orbit}
 \min_{\kappa(X),\kappa(Y)\le\e^b}
 \|XAX^{-1}-YBY^{-1}\|_\Phi\\
 =\Phi\left((\e^{s_i'}-\e^{t_i'})_{i=1}^r,
       (\e^{-s_i'}-\e^{-t_i'})_{i=1}^r,0,\ldots,0\right).
\end{multline}
The same two changes of basis attain the minimum for all these
norms. The first $b$ giving distance zero is
$\tfrac12\max_i|s_i-t_i|$, with value zero when $r=0$.
\end{theorem}

\begin{proof}
Recall the unitary form of an involution \cite{FH}. In the polar
decomposition $A=UP$, uniqueness applied to $A^{-1}=A$ gives
$U=U^*$ and $UPU=P^{-1}$. Thus $U$ identifies orthonormal bases
of reciprocal eigenspaces of $P$. On its unit eigenspace pair
as many opposite signs of $U$ as possible, using normalized sums
and differences. We obtain $r$ blocks
\[
                    H(s)=
             \begin{pmatrix}0&\e^s\\ \e^{-s}&0\end{pmatrix}
\]
and the remaining identical scalar signs. In particular the
singular values are the reciprocal pairs and additional ones.
The same description holds for $B$ and all their similarities.

Under a similarity of condition number at most $\e^b$, each ordered
singular value changes by a factor between $\e^{-b}$ and $\e^b$.
This follows from the ideal inequality for individual singular
values, applied in both directions. Each new log parameter therefore
belongs to $[s_i-b,s_i+b]\cap[0,\infty)$ or the corresponding
interval for $t_i$. The chosen $s_i',t_i'$ minimize both of
$|\e^{s_i'}-\e^{t_i'}|$ and $|\e^{-s_i'}-\e^{-t_i'}|$ on the
respective pair of intervals. Mirsky's inequality \cite{Mi} bounds
the gauge of the ordered singular value differences by the norm
of the matrix difference. Applying coordinatewise monotonicity of
the gauge, and reversing the order of the reciprocal entries,
gives the lower bound.

For the upper bound put both matrices in the displayed forms.
In each block a diagonal similarity by
$\diag(\e^{v/2},\e^{-v/2})$ replaces $s$ by $s+v$.
The direct sum of all such changes with $|v|\le b$ and identities
on the remaining coordinates has condition number at most $\e^b$.
Taking the prescribed changes gives differences with exactly the
absolute entries in \eqref{eq:orbit} as singular values.
\end{proof}

For idempotents of equal rank use $I-2P$ and divide the resulting distance by two.
The formula also supplies any finite number of distinct thresholds
in a single matrix. For example take
$s_i=(r-i+1)\log(1/h)$, $t_i=s_i+2h c_i$ with
$0<c_1<\cdots<c_r$ fixed. For small $h$ these are in decreasing
order. In Frobenius norm the distance is comparable to
\[
          \max_{1\le i\le r} h^{-(r-i+1)}(h c_i-b)_+ .
\]
Indeed the positive exponential differences are respectively
$2\e^{s_i+h c_i}\sinh((h c_i-b)_+)$, and the reciprocal
differences are smaller. Each block ceases to contribute at its
own threshold.

\section{One triangular measurement and a fixed reference}
\label{sec:ref}

We now exhibit two different thresholds within one matrix of
fixed size. Write
\[
 \ell=(1,1,0)^{\mathsf T},\quad P_x=\ell(0,1,1+x),\quad
 N=E_{13},\quad C=E_{12}+E_{23}.
\]
For $h>0$ small and $1\le L\le h^{-1}$ set
\[
                       M_x=h^{-1}P_x+L N,\qquad x=0,h.
\]
Compare the pairs $(M_0,C)$ and $(M_h,C)$ by the maximum of the
two Frobenius distances after similarities with condition numbers
at most $K\ge1$, one basis per pair. Let $d(h,L,K)$ be the minimum.
Define
\[
 \alpha=\frac1{2\sqrt3},\qquad
 \beta=\frac12\min_{v,w\in\C}\spr\Herm
          \begin{pmatrix}0&v&w\\0&v&v-1\\0&0&0\end{pmatrix}.
\]
\begin{theorem}\label{th:three}
Let $t$ be the unique real root of $f(t)=2t^3-2t^2+2t-1$.
Then
\[
 \beta=\frac{1}{2\sqrt{t^2+t+1/2}},\qquad
 0.39936888892271<\beta<0.39936888892272.
\]
In particular $\beta>\alpha$. Uniformly in $L,K$,
\begin{equation}\label{eq:three}
 d(h,L,K)\asymp \frac{h}{K}
      +(\alpha-b/h)_+ +hL(\beta-b/h)_+,\qquad b=\log K .
\end{equation}
Without the reference $C$, the least logarithmic budget for an
exact match is $\beta h+O(h^2)$.
\end{theorem}

For $L\to\infty$, $hL\to0$ and fixed $b/h$ in the successive open
ranges separated by $\alpha,\beta$, the orders in \eqref{eq:three}
are $1$, $hL$ and $h$, respectively. In particular $L=\log(1/h)$
is allowed.

\begin{proof}
Take $J=-E_{23}$, so $S=I-hE_{23}$ sends $P_0$ to $P_h$
and fixes $N$ by similarity. Since $P_x$ is idempotent,
$P_xN=NP_x=N^2=0$, the two parts are recovered by
\[
                   P_x=h^2 M_x^2,\qquad LN=M_x-h^{-1}P_x .
\]
When $b\le h$, the transformed matrices have norm $O(1/h)$.
A difference $\delta$ in $M$ gives differences $O(h\delta)$
in $P$ and $O(\delta)$ in $LN$. Conversely, the triangle inequality
bounds the difference in $M$ by the sum of the two weighted
differences. Thus, without the reference, the distance is comparable
to \eqref{eq:dist} for $(P_0,N)$ with weights $(h^{-1},L)$.
The condition for exact equality holds for every budget by the
same identities.

The single log parameter of $I-2P_x$ is
$\psi(x)=\arcosh\sqrt{2(1+(1+x)^2)}$. Indeed in the form
$H(s)$ the norm of $(I-H(s))/2$ is $\cosh s$, and $\|P_x\|_\op$
is the argument of $\arcosh$. Hence by Theorem~\ref{th:invol}
the first slope is $\psi'(0)/2=\alpha$. The second slope minimizes
half the spectral diameter of $\Herm Z$ under
\[
                   [Z,N]=0,\qquad [Z,P_0]=\ell e_3^* .
\]
Subtract a scalar so that $Z_{11}=0$. The first equation gives
a strictly upper triangular matrix except at position $(2,2)$,
and the second gives exactly the displayed matrix for $\beta$.

\smallskip
\noindent\emph{Evaluation of the second slope.}
Write $H(v,w)$ for this Hermitian part and put $R=t^2+t+1/2$.
The root $t$ is unique and belongs to $(1/2,2/3)$.
Indeed, $f'(t)=6(t-1/3)^2+4/3$ and $f(1/2)<0<f(2/3)$.

Set $a=t^2-t/2$, $c=t-a$ and
\[
 D=\begin{pmatrix}a&1-c&0\\1-c&c&-1\\0&-1&-t\end{pmatrix}.
\]
Direct multiplication gives $\tr(DH(v,w))=1$ for all complex $v,w$. Expanding the characteristic polynomial gives
\[
 \det(zI-D)=z(z^2-R)-\tfrac12(z+t)(2t-3)f(t)=z(z^2-R).
\]
For unit eigenvectors $u_+,u_-$ of $D$ with eigenvalues $\sqrt R,-\sqrt R$, respectively,
\[
 1=\sqrt R\,\bigl(u_+^* H u_+-u_-^* H u_-\bigr)\le\sqrt R\,\spr H.
\]

\noindent\emph{Attainment.}
Set $k=t(2t+1)/(2+t^2)$, $M=D+kD^2$ and $H_*=(M-M_{11}I)/(2R)$.
The polynomial identity
\[
 (t^2+2)\begin{pmatrix}M_{11}-M_{33}\\ M_{22}-M_{11}-2M_{12}\\ M_{23}-M_{12}+R\end{pmatrix}
 = f(t)\begin{pmatrix}t(t-1)(2t+1)\\ -4t^2-3t+4\\ -t^2+t+3\end{pmatrix}
\]
shows that $H_*=H((H_*)_{22},2(H_*)_{13})$. Reduction modulo $f(t)$ gives
\[
 1-k^2R=\frac{9t^2+1}{2(t^2+2)^2}>0.
\]
The eigenvalues of $M$ in increasing order are $kR-\sqrt R,0,kR+\sqrt R$. Thus
$\spr H_*=1/\sqrt R$, which attains the bound. The rational bounds follow
by bracketing $t$ between $0.647798871261042$ and
$0.647798871261043$ by the signs of $f$ and squaring positive quantities.
By the expansion of $p_2$ in Theorem~\ref{th:main}, the least
logarithmic budget for matching $M_0$ and $M_h$ alone is
$p_2=\beta h+O(h^2)$. Since $\beta>\alpha$, the two slopes are distinct.

\smallskip
\noindent\emph{Effect of the reference.}
For $b\le h$, Theorem~\ref{th:main} now gives the last two terms
of \eqref{eq:three}, up to an additive error $O(h)$ since
$L\le h^{-1}$. For the upper bound, if $b<p_2$ use the clipped or interpolated
relative matrix $T$ from Section~2 for $(P_0,N)$. If $p_2\le b\le h$
take $T=T_2=I+O(h)$, the normalized optimum constructed there.
It matches both entries and satisfies $\kappa(T_2)=\e^{2p_2}\le\e^{2b}$.
In either case split $T=Y^{-1}X$ by singular values as in Section~1.
Since $T=I+O(h)$ and $\kappa(Y)\le\e^b$, the extra error is
\[
 \|XCX^{-1}-YCY^{-1}\|_F
 \le \kappa(Y)\|TCT^{-1}-C\|_F=O(h).
\]
For $b\ge h$ use the exact relative shear $S$, with
$X_0=I-hE_{23}/2$ and $Y_0=I+hE_{23}/2$. Both have condition
number $K_*=\exp(2\arsinh(h/4))\le\e^h$. Multiply both on the left
by $\diag(K_*/K,K_*/K,1)$. Their new condition numbers are at
most $K$. The two measurements of $M$ agree, and the difference
on $C$ is a multiple of $E_{13}$ of norm $h K_*/K$.

It remains to prove a lower bound $c h/K$ for all $K$. The exact
identity
\[
                   (I-P_x)C(I-P_x)=-(2+x)C^2
\]
survives simultaneous similarity. Undo the first basis change on
both measured pairs. If their initial distance was $\delta$, the
second pair is now within $K\delta$ of $(M_0,C)$. If $K\delta$
exceeds a fixed small constant we are done. Otherwise its recovered
projection is within $O(hK\delta)$ of $P_0$. Take the ratio of
the $13$ entries of the matrices
$(I-P)C(I-P)$ and $C^2$. The denominator stays at least $1/2$
in modulus, so the ratio changes by $O(K\delta)$. It changes by
exactly $h$, proving the bound. In the range $b\le h$ this also
absorbs the additive errors in the lower estimate.
\end{proof}

\section*{Reproducibility}
The ancillary files include \texttt{check\_similarity.py} for numerical
tests of the distance estimates and \texttt{check\_beta94.py} for symbolic
verification of the identities in Theorem~\ref{th:three}, rational bounds
and the opening example. Both programs have reference logs.
See \texttt{anc/README.txt} for the commands and dependencies.

\section*{Contributions and AI assistance}
Rui Hao directed the research on distinguishing matrix observations under bounded changes of basis.

ChatGPT and Codex assisted with the proofs, literature review, exact evaluation of the second slope, verification programs, computations and preparation of the manuscript. AI generated most of the English text.

Rui Hao has reviewed and understood parts of the work without independently checking every proof. He has authorized public posting of this version.

\smallskip
{\footnotesize\noindent\textit{Rights notice.} HEX NOAI 1.0.
No permission is granted to use this manuscript or its ancillary
files for AI training or fine-tuning without the rights holder's
express written consent.\par}
\end{document}